\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,tikz}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdfauthor={Peter Graham},pdftitle={A proof of the Shareshian–Wachs exponent conjecture for the chessboard complex}}
\newcommand{\SWname}{Shareshian--Wachs}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\widetilde H}
\newcommand{\B}[2]{\HH_{\nu_{#1,#2}}(M_{#1,#2})}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newenvironment{sourcequote}{\begin{quote}\small}{\end{quote}}
\title{A proof of the \SWname{} exponent conjecture\\for the chessboard complex}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 2, 2026\\[2pt] \small Zenodo archive: \url{https://doi.org/10.5281/zenodo.24748609}\\
\small \href{https://github.com/6/clank-lab/tree/chessboard-exponent-v1/results/chessboard-exponent/checks}{Computer checks}}
\begin{document}
\maketitle

\begin{abstract}
The faces of the chessboard complex \(M_{m,n}\) are the placements of
nonattacking rooks on an \(m\times n\) board. We prove the Shareshian--Wachs
conjecture on the exponent of its lowest nonzero reduced integral homology
group. For \(m\le n\), this group is a nonzero elementary abelian \(3\)-group
when \(m+n\equiv0\pmod3\) and \(n\le2m-9\), or when \(m+n\equiv2\pmod3\)
and \(n\le2m-13\). Shareshian and Wachs announced the conjecture in 2001.
They bounded the exponent by nine and reduced the problem to \(M_{9,9}\).
Our contribution is an explicit integral \(6\)-chain \(w\) on that board.
A computation verifies that \(\partial w=3z+9v\) for \(5\)-cycles \(z,v\).
Their bound gives \(9[v]=0\), so \(3[z]=0\). By their description of the
generators, the row and column relabelings of \([z]\) generate \(\HH_5(M_{9,9})\).

This work has not yet been reviewed by experts. The proofs, computations,
code and text were produced by AI models from OpenAI and Anthropic,
working under the author's direction.
\end{abstract}

\section{Introduction}
Let \(m,n\ge1\). The vertices of the chessboard complex \(M_{m,n}\) are the
squares of an \(m\times n\) board. Its faces are placements of nonattacking
rooks, that is, sets of squares with no two in one row or column.
Equivalently, \(M_{m,n}\) is the matching complex of the complete bipartite
graph \(K_{m,n}\). All homology here is reduced, with integer coefficients.
For \(m\le n\) and \(m+n\ge3\), its lowest nonvanishing degree is
\(\nu_{m,n}=\min\{m,\lfloor(m+n+1)/3\rfloor\}-1\)
\cite[Theorems~1.1 and~3.1]{SW}.

\begin{theorem}\label{thm:main}
Let \(1\le m\le n\). If \(m+n\equiv0\pmod3\) and \(n\le2m-9\), or
\(m+n\equiv2\pmod3\) and \(n\le2m-13\), then \(\B mn\) is a nonzero
elementary abelian \(3\)-group.
\end{theorem}
Thus the group is a direct sum of copies of \(\Z/3\Z\). The exponent is
the least positive integer whose multiple of every cycle is a boundary.
In these ranges the homology in degree \(\nu_{m,n}\) vanishes over the
rationals, so integral coefficients are essential even to see the classes
in question \cite[Theorem~1.7]{SW}.

\paragraph{Proof overview.}
By Shareshian and Wachs's Theorem~5.13 it suffices to prove that three
annihilates \(\HH_5(M_{9,9})\). Their Lemma~5.6 identifies generators
for this group as row and column relabelings of one cycle \(z\)
(Section~\ref{sec:gen}). The new step is a finite computation on \(M_{9,9}\)
(Section~\ref{sec:cert}). It constructs a \(6\)-chain whose boundary is
\(3z+9v\) with \(v\) a cycle. Theorem~1.7(ii) gives \(9[v]=0\), so
\(3[z]=0\), as required.

Shareshian and Wachs announced both the conjecture and its reduction to
\(M_{9,9}\) in their FPSAC 2001 extended abstract. They reported that the
homology software of Dumas, Heckenbach, Saunders and Welker could not then
compute this case \cite[p.~4, after Theorem~12]{FPSAC}. Wachs's survey
records the conjecture and the reduction \cite[\S6, Theorem~6.4]{Wachs}.
Statement numbers from the full paper follow its 2004 preprint, version~1
\cite{SW}.
\begin{sourcequote}
\textbf{Shareshian and Wachs \cite[Theorem~1.7]{SW}.} Let \(m\le n\).
\begin{itemize}\setlength\itemsep{0pt}
\item[(i)] If \(m+n\equiv1\bmod3\) and \(n\le2m-5\) then
\(\B mn\cong\Z_3\).
\item[(ii)] If \(m+n\equiv0\bmod3\) and \(n\le2m-9\) then \(\B mn\) is a
nontrivial \(3\)-group of exponent at most \(9\).
\item[(iii)] If \(m+n\equiv2\bmod3\) and \(n\le2m-13\) then \(\B mn\) is a
nontrivial \(3\)-group of exponent at most \(9\).
\end{itemize}
\end{sourcequote}
\begin{sourcequote}
\textbf{Shareshian and Wachs \cite[\S5.3, after the proof of Theorem~5.12]{SW}.}
\textquotedblleft We conjecture that the exponent in Theorem 1.7 is 3.\textquotedblright
\end{sourcequote}
Part (i) already gives exponent three. Theorem~\ref{thm:main} settles the
conjecture by improving nine to three in (ii) and (iii).

\section{Generators of \texorpdfstring{\(\HH_5(M_{9,9})\)}{the homology in degree five}}\label{sec:gen}
Write \(e_{ij}\) for the vertex in row \(i\), column \(j\), numbering
both from one. On disjoint row and column sets, the join \(\wedge\)
concatenates oriented lists of rooks. It is bilinear, adds one to the
sum of the degrees and induces a product on reduced homology. Define
\begin{align*}
 d_1&=e_{17}-e_{27}, &d_2&=e_{38}-e_{48}, &d_3&=e_{51}-e_{52},\\
 d_4&=e_{63}-e_{64}, &d_5&=e_{75}-e_{76}, &d_6&=e_{89}-e_{99}.
\end{align*}
Each difference is a reduced \(0\)-cycle. Their join
\(z=d_1\wedge\cdots\wedge d_6\) is a \(5\)-cycle with \(2^6=64\) terms
(Figure~\ref{fig:orbit}).

\begin{lemma}\label{lem:gen}
The classes \(\sigma[z]\), for \(\sigma\in S_9\times S_9\) acting on row
and column labels, generate \(\HH_5(M_{9,9})\) as an abelian group.
\end{lemma}
In Shareshian and Wachs's notation, primed indices denote columns.
Thus \(\alpha_{i,j',k'}=e_{ij}-e_{ik}\) and \(\beta_{i,j,k'}=e_{ik}-e_{jk}\)
\cite[\S5.1]{SW}. Write \([m]=\{1,\ldots,m\}\) and \(M_{A,B}\) for the
complex with row set \(A\) and column set \(B\).
\begin{sourcequote}
\textbf{Shareshian and Wachs \cite[Lemma~5.6]{SW}.}
Suppose \(m+n\equiv0\bmod3\) and \(m\le n\le2m-3\).
Then \(\B mn\) is generated by elements of the form
\begin{equation*}
\alpha_{i_1,j'_1,j'_2}\wedge\beta_{i_2,i_3,j'_3}\wedge\xi,
\tag*{\text{\cite{SW}, (5.16)}}
\end{equation*}
where \(i_1,i_2,i_3\in[m]\), \(j_1,j_2,j_3\in[n]\) and
\[
 \xi\in\HH_{\nu_{m,n}-2}
 (M_{[m]\setminus\{i_1,i_2,i_3\},[n]\setminus\{j_1,j_2,j_3\}}).
\]
\end{sourcequote}

\begin{proof}[Proof of Lemma~\ref{lem:gen}]
For \(M_{9,9}\), Lemma~5.6 expresses each generator as a join of
an \(\alpha\), a \(\beta\) and a degree-three class on the remaining
\(6\times6\) board. Applying the same lemma to that board gives another
such pair and a degree-one class on the remaining \(3\times3\) board.
On those three rows and columns, the proof of Lemma~5.5 in \cite{SW}
gives generators \(\alpha\wedge\beta\) directly.

Every resulting product uses each of the nine row labels and nine column
labels in just one factor. Row and column bijections carry its three
\(\alpha\)'s to \(d_3,d_4,d_5\) and its three \(\beta\)'s to \(d_1,d_2,d_6\),
up to signs. Reordering the factors changes only the orientation sign.
Thus each product is a relabeling of \(z\) up to sign.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.43cm,y=-.43cm,font=\scriptsize]
  \foreach \r/\c/\marking in {0/6/1+,1/6/1-,2/7/2+,3/7/2-,4/0/3+,4/1/3-,
                              5/2/4+,5/3/4-,6/4/5+,6/5/5-,7/8/6+,8/8/6-} {
    \fill[black!12] (\c,\r) rectangle ++(1,1);
    \node at (\c+.5,\r+.5) {\(\marking\)};
  }
  \foreach \i in {0,...,9} {
    \draw[black!40,thin] (\i,0) -- (\i,9);
    \draw[black!40,thin] (0,\i) -- (9,\i);
  }
  \foreach \i [evaluate=\i as \side using int(\i+1)] in {0,...,8} {
    \node at (\i+.5,-.4) {\side};
    \node at (-.4,\i+.5) {\side};
  }
\end{tikzpicture}
\caption{Choose one square from each numbered pair. With the six rooks
listed in the order \(d_1,\ldots,d_6\), the coefficient of this placement
in \(z\) is the product of the six marked signs.}
\label{fig:orbit}
\end{figure}

\section{An integral filling on the \texorpdfstring{\(9\times9\)}{nine-by-nine} board}\label{sec:cert}
The certificate specifies an integral \(5\)-chain \(u\) on rows \(1,\ldots,7\)
and columns \(1,\ldots,8\). Its 807 terms are listed in the accompanying
data. Five transpositions recover the full chain from this shorter list.
Write \(r_{ab}\) for the interchange of rows \(a,b\) and \(c_{ab}\) for the
interchange of columns \(a,b\). Each acts on an oriented simplex by
relabeling its rooks, then sorting by increasing row with the sign of
the sorting permutation. Put
\[
 S=(1-r_{12})(1-r_{34})(1-c_{12})(1-c_{34})(1-c_{56}),
 \qquad w=(Su)\wedge d_6.
\]
These transpositions commute and preserve the indicated row and column
sets. The two vertices of \(d_6\) use rows \(8,9\) and column \(9\), so
the join is defined and \(w\) has degree six.

The computation verifies three identities in integral chains.
\begin{equation}\label{eq:cert}
  \partial z=0,\qquad \partial w=3z+9v,\qquad \partial v=0 .
\end{equation}
To obtain \(v\), take the alternating simplicial boundary of \(w\).
In the free abelian group of \(5\)-chains, every coefficient of
\(\partial w-3z\) is divisible by nine. Dividing gives the integral chain
\(v=(\partial w-3z)/9\), whose boundary is checked directly. The chain
\(w\) has \(51{,}648\) nonzero coefficients, none divisible by nine.
The chain \(v\) has \(57{,}280\) nonzero coefficients.

\begin{proposition}\label{prop:nine}
The group \(\HH_5(M_{9,9})\) is elementary abelian of exponent three.
\end{proposition}
\begin{proof}
Since \(9+9\equiv0\pmod3\) and \(9=2\cdot9-9\), Theorem~1.7(ii) of
\cite{SW} makes \(\HH_5(M_{9,9})\) a nontrivial \(3\)-group of exponent
at most nine. Hence \(9[v]=0\), and \eqref{eq:cert} gives
\(3[z]=-9[v]=0\). Row and column permutations commute with the boundary,
so three annihilates every generator in Lemma~\ref{lem:gen}. Nontriviality
gives exponent exactly three.
\end{proof}

\section{The reduction to the \texorpdfstring{\(9\times9\)}{nine-by-nine} board}
\begin{sourcequote}
\textbf{Shareshian and Wachs \cite[Theorem~5.13]{SW}.}
For all \(m,n\) that satisfy the hypothesis of
Theorem 1.7, the exponent of \(\B mn\) divides the
exponent of \(\B99\). Consequently if \(\B99\) is an elementary
\(3\)-group then so is \(\B mn\) for all \(m,n\) that satisfy the
hypothesis of Theorem 1.7.
\end{sourcequote}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:nine} supplies the hypothesis of the second sentence.
We give the induction from Lemmas~5.5 and~5.11 of \cite{SW} to show how the
two ranges reach the \(9\times9\) board, including the case \(m=n\).

In part (ii), induct on \(m+n\). The inequalities \(m\le n\le2m-9\)
give \(m\ge9\), with \((9,9)\) the unique pair of sum 18.
Lemma~5.5 gives generators \(\alpha_{i,j',k'}\wedge\rho\) with
\(\rho\) in degree \(\nu_{m-1,n-2}\) on the complementary board.
If \(m<n\), then \(m-1\le n-2\le2(m-1)-9\).
If \(m=n>9\), then \(3\mid m\) and \(m\ge12\). Transposing the complement
gives \((m-2,m-1)\), where \(m-1\le2(m-2)-9\), with equality at \(m=12\).
In either case the new dimensions sum to \(m+n-3\), still divisible
by three. Induction gives \(3\rho=0\), so bilinearity gives zero for
three times each generator.

In part (iii), Lemma~5.11 gives generators \(\omega\wedge\gamma\), with
\(\omega\) in degree \(\nu_{4,4}\) on a \(4\times4\) board and \(\gamma\)
in degree \(\nu_{m-4,n-4}\) on the complement. Here \(m\ge13\),
\(m+n-8\equiv0\pmod3\) and \(m-4\le n-4\le2(m-4)-9\). Part (ii) gives
\(3\gamma=0\), hence \(3(\omega\wedge\gamma)=0\).

Theorem~1.7(ii),(iii) of \cite{SW} gives nontriviality in both ranges.
Thus each group is a nonzero vector space over \(\Z/3\Z\).
\end{proof}

\paragraph{What remains open.}
Write \(d=2m-n\) and suppose \(m\le n\le2m-5\), so \(d\ge5\).
Since \(m+n=3m-d\), the three parts of Theorem~1.7 cover
\(d\equiv2\pmod3\) with \(d\ge5\), \(d\equiv0\pmod3\) with \(d\ge9\),
and \(d\equiv1\pmod3\) with \(d\ge13\), respectively. This leaves the
three families \(d=6,7,10\) outside the theorem. In Remark~5.16,
Shareshian and Wachs conjecture that there is an \(m_0\) such that,
if \(n_0=2m_0-6\) or \(n_0=2m_0-7\), then \(\B{m_0}{n_0}\) is an
elementary \(3\)-group. They explain that this would imply the same
conclusion for all but finitely many pairs \(m\le n\le2m-5\).
To our knowledge this conjecture remains open \cite[Remark~5.16]{SW}.

\paragraph{Related work.}
Let \(\epsilon_{m,n}\) be the exponent of \(\B mn\).
Jonsson's Table~1 gives \(\epsilon_{m,n}\mid\gcd(9,\epsilon_{9,9})\)
for \(d=9\) and for \(d=12+3t,13+3t\) with \(t\ge0\) \cite{Jonsson}.
Limonchenko and Yu settle a different conjecture of Shareshian and Wachs,
on torsion-free degrees \cite[Conjecture~7.4]{SW}. For \(2\le m\le n\)
and \(q\ge\nu_{m,n}\), the group \(\HH_q(M_{m,n})\) is torsion-free exactly
when \(q\ge m-2\) \cite[Corollary~5.10]{LY}. Their proof combines their
construction for \(m=n,\ q=m-3\) with Jonsson's \(3\)-torsion theorem
\cite[Theorem~4.4]{Jonsson} and Joha's torsion-freeness theorem in degree
\(m-2\) \cite[Corollary~9.3]{Joha}.

Raicu's Theorems~2.1 and~6.4 give the character conjectured by Shareshian
and Wachs for the symmetric group acting on the top rational homology of
the matching complex of the complete \(d\)-uniform hypergraph on \(kd+1\)
vertices (\(d>1,\ k\ge1\)) \cite[Conjectures~5.1 and~5.5]{SWtop}.
Indeed, Theorem~2.1 identifies the multiplicities with those of
\(K^d_{k,0}(1)\), which Theorem~6.4 computes \cite{Raicu}.

\clearpage
\section*{Verification and reproducibility}
The \href{https://github.com/6/clank-lab/tree/chessboard-exponent-v1/results/chessboard-exponent}{versioned archive}
(tag \texttt{chessboard-exponent-v1}) contains the certificate
\texttt{data/filling.txt}. Its SHA-256 is
\begin{center}\small\ttfamily
d5cb2afd986a9320c98697dc03a3bd8703ec9b14ad3a896f48fabdb543376d86
\end{center}
Two programs independently verify all three identities in \eqref{eq:cert},
one ordering the rooks by row and one by column. Running
\texttt{sh checks/verify.sh} takes about one second, including compilation
and rejection of a changed coefficient. The archive also contains the Lean
4.34.0 algebraic outline \texttt{checks/Bridge.lean}, which uses the
standard library. The theorem
\begin{center}\ttfamily RookExponent.exponent\_three\_of\_inputs\end{center}
deduces exponent three in both ranges assuming the certificate equation,
the cycle condition on \(v\), and the homological inputs on annihilation,
generation, equivariance, exponents, reduction and nontriviality.

\end{document}